\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,hyperref,microtype}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue, pdftitle={Sequential auxiliary information for Jacobi transfer recovery: precision and regularity}, pdfauthor={Atsuo Sadahiro}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\Om}{\omega}
\newcommand{\sgn}{\operatorname{sgn}}
\DeclareMathOperator{\diag}{diag}
\title{Sequential auxiliary information for Jacobi transfer recovery:\\ precision and regularity}
\author{Atsuo Sadahiro\\\small\href{https://orcid.org/0009-0007-0245-0426}{ORCID: 0009-0007-0245-0426}}
\date{Preprint v1.0.0 --- 9 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We investigate deterministic sequential radius measurements for recovery of the transverse Jacobi transfer in a calibrated class of vacuum plane waves. At cubic sampling accuracy, exact real auxiliary outputs allow a logarithmic radius-only measurement count, by finite-dimensional sequential recovery and, conditionally on the external adaptive collision theorem, a matching lower bound. We distinguish this idealized setting from bounded, Lipschitz-normalized queries with adversarial noise. A physical packing forces a fourth-root count up to a logarithmic factor at noise of cubic order. Uniform Taylor control restores the fourth-root order under sufficient regularity conditions. For recorder-dependent selection, a quantitative tangent-kernel obstruction shows that four queries require noise smaller than cubic order under any fixed uniform differentiability modulus; five suffice at cubic-order noise if the permitted class contains the normalized batch design. A further conditioned exact-history obstruction forces normalized tangent degeneration for any cubic-accurate four-query rule satisfying the uniform Taylor assumptions. Its relative residual formulation is invariant under invertible changes of frozen reply coordinates. With all-base Taylor control on a qualifying prefix alone, a continuous common-history graph gives the same degeneration restriction even when the remaining measurements are merely continuous. The lower-bound proof uses exact common-recorder pulses, a sign-independent radius library, a centered-cell estimate at grid size $N\ge C d^2$ for parameter dimension $d$, and a uniform rank-five Jacobian bound. The general Lipschitz logarithmic gap and optimal regularity thresholds are not resolved here. Our adopted bounds give three to four exact recorder-dependent measurements; a sharper announced lower bound is not used. The batch upper bounds and exact-output topological inputs are cited rather than claimed as new results.
\end{abstract}

\section{Model, scope and information classes}
The batch problem in \cite{batch} treats calibrated affine time and an oriented parallel screen. We retain its mathematical model, not a new derivation of the vacuum equations. Our question is how finite output precision and regularity constrain the savings attainable by sequential selection. The generic noisy alphabet principle and sequential recovery theorems are established tools \cite{noisy,knu,ullrich}; the lower bounds here depend on their physical realization in the specified model.

Our candidate contributions are the amplitude-uniform common-recorder estimates, including the centered-cell grid improvement (Lemmas~\ref{lem:pair}--\ref{lem:sign}); the general-modulus necessary precision bound (Theorem~\ref{thm:modulus} and Corollary~\ref{cor:precision}); and conditioned exact-history and prefix obstructions (Theorems~\ref{thm:conditioned} and \ref{thm:prefix}). The standard fixed-point, linear-algebra, adaptive recovery and finite-alphabet principles themselves are not claimed as new. Section~\ref{sec:summary} distinguishes these contributions from the public batch study and the retained internal companion.

Fix $0<R\le 1/2$ and $\gamma>0$. An admissible pulse $Q\in C^2([0,1];\C)$ has $Q,Q',Q''=0$ at both endpoints and $\norm{Q''}_2\le R$. Put $w=Q'$, $e=|w|^2$, and
\begin{equation}\label{eq:model}
 C(z)=\begin{pmatrix}\Re z&\Im z\\\Im z&-\Re z\end{pmatrix},\qquad
 F'=C(w)F,\quad F(0)=I,\qquad r''=-er,\quad (r(0),r'(0))=(1,0).
\end{equation}
Here $I$ is the $2\times2$ identity. The target, with endpoint factors evaluated at $1$, is the actual block transfer
\begin{equation}\label{eq:transfer}
 M(Q)=\begin{pmatrix}rF&rF\Gamma\\r'F&r'F\Gamma+r^{-1}F^{-T}\end{pmatrix},\qquad
 \Gamma=\int_0^1 r^{-2}F^{-1}F^{-T}\dd u.
\end{equation}
The causal recorder satisfies $V'=\gamma(Q-V)$, $V(0)=0$. It is sampled at $ih$ for $0\le i\le N$, where $N$ is even and $h=N^{-1}$; either $V$ alone or $(V,V')$ is recorded. Except for upper bounds explicitly mentioning recorder noise $\eta$, recorder data are exact. If used, $0\le\eta\le R$ bounds the absolute error of each complex recorder value. By Cauchy--Schwarz, $\int e\le R^2/2\le1/8$. Until a first zero, $r\le1$, $r\ge1-\int e\ge7/8$, so no such zero occurs. In particular $\norm{r'}_\infty\le1/4$. Gronwall bounds $F,F^{-1}$ uniformly, using $\norm{C(w)}=|w|$ and $\norm{w}_1\le R$. Matrix errors use the Euclidean operator norm. Unless dependencies are indicated otherwise, positive constants $c,C$ may change between occurrences and depend on the fixed $R,\gamma$ and reference polynomials, but not on $N,d,t,x,y$, background signs or branch histories. Constants in regularity and accuracy results may additionally depend on the fixed modulus and fixed accuracy or noise parameters.

Write $d_0(r,s)=\norm{r-s}_\infty$, $d_1(r,s)=d_0(r,s)+\norm{r'-s'}_\infty$. A deterministic rule queries a real functional of the physical radius at each step; it may choose that functional arbitrarily from the previous returned values, and in the \emph{recorder-dependent} class also from the recorder datum. In the \emph{radius-only} class the choice of every query and the stopping rule are independent of the recorder. The final estimate may use the recorder in either class. We count the maximum number $n$ of queries; pad shorter branches with constant queries. Each condition on a functional is imposed at a fixed history, not on the dependence of the functional on history.

For exact auxiliary outputs, require continuity in $d_1$ only. In the noisy model, a query $\lambda$ has range in $[-1,1]$ on physical radii, and the return may differ from $\lambda(r)$ by any real error at most $\delta$, $0\le\delta<1$. Unless explicitly dropped, require $|\lambda(r)-\lambda(s)|\le d_1(r,s)$. For $\nu\in\{1,2\}$ we also consider the uniform Taylor condition
\begin{equation}\label{eq:taylor}
 \abs{\lambda(s)-\lambda(r)-L_{\lambda,r}(s-r)}
 \le d_{2-\nu}(r,s)\Om(d_{2-\nu}(r,s)),\qquad
 \norm{L_{\lambda,r}}_{(C^1)^*}\le1,
\end{equation}
where $\norm{f}_{C^1}=\norm f_\infty+\norm{f'}_\infty$, the linear functional acts on this space, and $\Om$ is nonnegative, nondecreasing and tends to zero at zero. The same modulus must work for all $N$, histories, queries and physical base radii. The existence of an ambient bounded linear functional on $C^1$ with the stated norm and a common remainder modulus is an assumption on the permitted query family; individual pointwise differentiability does not suffice. The position-controlled case $\nu=2$ restricts only the remainder; affine derivative observations are allowed. The power case is $\Om(s)=D s^\beta$, $0<\beta\le1$, $D\ge2$ fixed. Let $E$ denote a rule's worst error over physical pulses and all allowed errors. Cubic accuracy means $E\le K h^3$ for a constant $K$ independent of $N$. All measurement-count statements are asymptotic uniform-order assertions as even $N\to\infty$, not exact finite-grid optima or claims for every prescribed value of $K$. Lower bounds use exact recorder data.

\paragraph{Upper inputs from the batch theorem.} We use the v1.0.0 batch results of \cite[Secs.~I.3--I.5, I.9--I.10]{batch}: (i) five recorder-dependent continuous coordinates (two endpoints and three entries of $\int r^{-2}S_*\dd u$, with a recorder-compatible reference $S_*=F_*^{-1}F_*^{-T}$) give error $O(h^3+\eta)$ and tolerate total coordinate error of that order; (ii) a predetermined vector of $O(N^{1/4})$ continuous coordinates tolerates total absolute auxiliary error $O(h^3+\eta)$; (iii) normalized versions give error $O(h^3+\eta+\delta)$ with a separate per-value error $\delta$; (iv) the mirror-wave sampling floor is $c h^3$ at exact recorder even with the whole radius known. In (i)--(iii) the choice of a feasible pulse is an existence argument, not a fast algorithm. The exact continuous-coordinate bounds (i) and (ii) use the total auxiliary discrepancy and Sections I.4 and I.5, respectively. The normalized per-value noise bound (iii) uses the design and noise estimates in Section I.10 (Theorem I.9); the mirror floor (iv) uses Section I.9. These are distinct error regimes. The batch paper proves the hybrid stability, sketch estimates and mirror floor; we do not reprove those inputs here.

For clarity, the normalized designs use endpoint values and weighted density observations
\begin{equation}\label{eq:weight}
 \lambda_k(r)=\tfrac13\int_0^1 (r^{-2}-1)k\dd u,\qquad \norm{k}_1\le1.
\end{equation}
They are bounded and $1$-Lipschitz because $r\in[7/8,1]$ and $2(7/8)^{-3}/3<1$. The derivative extends to $C^1$ as $L_{\lambda_k,r}(f)=-(2/3)\int r^{-3}fk\dd u$, of norm at most $(2/3)(8/7)^3<1$. Taylor formula gives remainder at most $(8/7)^4 d_0^2\le2 d_0^2$. The endpoint observations are affine, bounded by one, and have derivative norm at most one and zero remainder. Since all physical radii satisfy $d_0\le1/8$ and $d_1\le3/8$, we have $2d_0^2\le D d_{2-\nu}^{1+\beta}$ for $D\ge2$ and $0<\beta\le1$. Thus the normalized designs belong to both stated power classes. For an arbitrary smaller modulus or restricted observation class, upper claims require that the corresponding designs are included.

\section{Physical pulses and exact tangent estimates}
Set $p(s)=s^4(1-s)^4$ and $P(s)=10s^3-15s^4+6s^5$ on $[0,1]$. Denote $M_1=\int_0^1(p')^2=4/45045$, $M_2=\int_0^1(p'')^2=24/5005$, and $\int_0^1 p=1/630$. We may use $B_2=8/5$, $B_3=72/5$ as upper bounds on $\norm{p''}_\infty,\norm{p'''}_\infty$, respectively, by their Bernstein coefficients; $L_2=116/35\ge B_2$. Also $\norm{P''}_\infty\le60$. Choose $c_0=R/[4(1+B_3+\gamma B_2)]$ and $A=c_0^2M_2>0$.

Let $Q_*$ be an admissible background (in particular, $Q_*,Q_*',Q_*''$ vanish at both endpoints) with $\norm{Q_*''}_2\le R/4$. On a fine grid cell $[u_i,u_i+h]$ where $Q_*$ is constant, choose $s_i\in[3/4,5/4]$ and add the real hidden pulse $q_i$ with associated recorder increment $v_i$:
\begin{equation}\label{eq:pulse}
 v_i=c_0\gamma h^3\sqrt{s_i}\,p(s),\qquad
 q_i=c_0 h^2\sqrt{s_i}\,(p'(s)+\gamma h p(s)),\qquad s=(u-u_i)/h.
\end{equation}
Both are extended by zero. Since $q_i=v_i+v_i'/\gamma$ and $v_i,v_i'$ vanish at all grid nodes, the added recorder data vanish in both protocols. The endpoint conditions of $p$ through third order give a $C^2$ hidden pulse and $\norm{q''}_2\le\sqrt{5/4}\,c_0(B_3+\gamma B_2)\le R/2$ for the sum over disjoint cells. Thus $Q=Q_*+q$ is admissible. The exact energy on hidden cells is
\begin{equation}\label{eq:energy}
 e=e_*+h^2s_i K_h(s),\qquad K_h=c_0^2(p''+\gamma h p')^2,\qquad
 A_h=\int_0^1 K_h=A+c_0^2\gamma^2 h^2M_1.
\end{equation}
On other cells $e=e_*$. With $X=\diag(1,-1)$ and $Y=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$, the shear solution on a hidden cell is $F=\exp(q_i X)F_*$ and agrees with $F_*$ at its endpoints; it is $F_*$ off hidden cells. This uses constancy of $Q_*$ there, not a linearization of the exact solution.

\begin{lemma}[Volterra bounds]\label{lem:volterra}
If $b\ge0$, $\int b\le1/4$ and $v''+bv=f$ has zero initial values, then $\norm v_{C^1}\le(8/3)\norm{\int_0^{\cdot} f}_\infty$. Suppose the physical energy depends affinely on $x$ through $e_{tx}=e_0+t h^2 E_x$ for $0\le t\le1$, with $E_x$ linear and uniformly bounded on the chosen unit ball or cube. Write $r_0$ for the physical zero-parameter member, distinct from the background $r_*$. Assume also that the background coefficient $e_*$ and all physical coefficients are nonnegative with integral at most $1/4$, that $r_*,r_{tx}$ have the same initial values $(1,0)$, and that $\norm{e_0-e_*}_1\le C h^2$. In the hidden-cell construction \eqref{eq:energy}, this last condition holds because $e_0-e_*=h^2K_h$ on selected cells and zero elsewhere. The exact tangent $Zx$ solves
\begin{equation}\label{eq:tangent}
 (Zx)''+e_0 Zx=-h^2 E_x r_0,
\end{equation}
with zero initial values. Uniformly in $t$ and $x$,
\begin{align}
 \norm{r_{tx}-r_*}_{C^1}&\le Ch^2,\quad \norm{r_{tx}-r_0}_{C^1}\le Cth^2,\label{eq:crude}\\
 \norm{r_{tx}-r_0-tZx}_{C^1}&\le Cth^2\norm{r_{tx}-r_0}_\infty.\label{eq:residual}
\end{align}
\end{lemma}
\begin{proof}
Writing $J(u)=\int_0^u f$, integration yields $v(u)=\int_0^u J-\int_0^u(u-z)b(z)v(z)\dd z$ and $v'=J-\int_0^u bv$. Hence both sup norms are at most $(4/3)\norm{J}_\infty$. Subtraction of the exact focusing equations, with coefficient $e_{tx}$ on the left, gives the first bounds from $\norm{e_{tx}-e_*}_1\le C h^2$ and $e_{tx}-e_0=th^2E_x$, using the uniform radius bound. Subtracting the tangent equation gives the exact forcing $-th^2 E_x(r_{tx}-r_0)$ for the residual, with coefficient $e_0$. The same bound proves \eqref{eq:residual}; division by $t$ as $t\to0$ proves that $Z$ is the derivative. Only the integral bound on the nonnegative coefficient is required for the resolvent; the background comparison additionally uses the stated closeness hypothesis.
\end{proof}

\section{A growing sign-independent radius library}
Let $d\ge2$, $N\ge C_0 d^2$ with $C_0$ a sufficiently large fixed constant, and $\ell=h\lfloor N/(3d)\rfloor$, so $1/(6d)\le\ell\le1/(3d)$. On $d$ consecutive slots of length $3\ell$, take real $Q_*$ ramping to $\sigma_j a$, holding on the middle interval $B_j$ of length $\ell$, and returning to zero, using $P,1-P$ on the ramps. Here $a=R\ell^2/240$ and $\sigma_j\in\{-1,1\}$. Use zero on the unused tail. The background has $\norm{Q_*''}_2\le R/4$, and its radius $r_*$ is sign-independent and affine on each plateau. Define on $B_j$, with left endpoint $b_j$,
\[
 \psi_j(u)=\frac{\ell^2}{8L_2}p((u-b_j)/\ell),\qquad d_j=-\psi_j''/r_*,\qquad d_x=\sum_{j=1}^d x_j d_j,
\]
extended by zero. For $x\in[-1,1]^d$, the disjoint supports and $r_*\ge7/8$ imply $|d_x|\le1/7$. Put $s_i=1+d_x(m_i)$ on aligned plateau cells, $m_i$ their midpoints, and use \eqref{eq:pulse}. Then the exact energy perturbation from $x=0$ is $h^2 E_x$, where $E_x=d_x(m_i)K_h(s)$ on these cells and zero elsewhere. The physical radius $r_x$ is independent of $\sigma$, the recorder is independent of $x$ for a fixed $\sigma$, and $F(1)=I$ since the entire shear is real and returns to zero.

\begin{lemma}[Centered-cell and pair estimates]\label{lem:pair}
For any $x,y\in[-1,1]^d$ and $0<t\le1$,
\begin{equation}\label{eq:approx}
 \norm{\frac{r_{tx}-r_{ty}}{th^2}-A\sum_j(x_j-y_j)\psi_j}_{C^1}
 \le C\varepsilon_h,\qquad \varepsilon_h=h+h^2/\ell^2.
\end{equation}
In particular $d_0(r_{tx},r_0)\le Cth^2/d^2$, $d_1(r_{tx},r_{ty})\le Cth^2/d$, and
$\norm{r_{tx}-r_0-tZx}_{C^1}\le Ct^2h^4/d^2$.
\end{lemma}
\begin{proof}
First use Lemma~\ref{lem:volterra} for arbitrary pair subtraction: $W=(r_{tx}-r_{ty})/(th^2)$ satisfies $W''+e_{tx}W=-E_{x-y}r_{ty}$, with zero initial data. Thus $\norm{W}_{C^1}\le C$ and replacement by the background gives
$W''+e_* W=-E_{x-y}r_*+O(h^2)$ in uniformly bounded forcing, by \eqref{eq:crude}. This holds all the way to $t=0$ in the sense of uniform bounds for $t>0$.

For $z=x-y$ set $f_z=r_*d_z=-\sum z_j\psi_j''$. It has uniformly bounded sup norm and second derivative at most $C\ell^{-2}$ on each plateau. Symmetry of $p$ about $1/2$ and integration by parts yield
\begin{equation}\label{eq:center}
 J_h=\int_0^1(s-1/2)K_h(s)\dd s
 =2c_0^2\gamma h\int_0^1(s-1/2)p'p''\dd s=-c_0^2\gamma h M_1.
\end{equation}
Because $r_*$ is affine on every plateau cell, the exact weighted energy integral is
\begin{equation}\label{eq:cell}
 \int_{u_i}^{u_i+h}r_* E_z\dd u
 = h A_h f_z(m_i)+h^2r_*'(m_i)d_z(m_i)J_h.
\end{equation}
Comparing with $A\int_{u_i}^{u_i+h}f_z$, the first term's mean error and the second term are $O(h^3)$; midpoint quadrature costs at most $Ah^3\norm{f_z''}_\infty/24$. Summing at most $1/h$ complete cells and bounding a final partial cell by $Ch$ proves
\[\sup_u\abs{\int_0^u(r_*E_z-Af_z)\dd v}\le C(h+h^2/\ell^2).\]
The comparison $A\sum z_j\psi_j$ solves the background equation with forcing $-Af_z$, since $e_*=0$ on the supports. Apply Lemma~\ref{lem:volterra} to obtain \eqref{eq:approx}. Now $h/\ell^2\le36/C_0$, so $\varepsilon_h\le C\ell^2$, with an arbitrarily small coefficient on enlarging $C_0$. The bumps have position and derivative bounds $C\ell^2,C\ell$ and disjoint supports. This gives the first two consequences; \eqref{eq:residual} gives the last.
\end{proof}

\begin{lemma}[Sign-selected pair separation]\label{lem:sign}
With the preceding library, for each $x,y\in[-1,1]^d$ and $0<t\le1$ satisfying $\sum_j|x_j-y_j|\ge d/2$, there exists a sign background $\sigma$ (which may depend on $x,y,t$) such that
\begin{equation}\label{eq:separate}
 \norm{M_{\sigma,tx}-M_{\sigma,ty}}\ge c th^2/d^4.
\end{equation}
The two recorder data agree within that background. No equality of recorder data across signs is asserted.
\end{lemma}
\begin{proof}
Write $\rho_x=r_{tx}^{-2}$, $q_x=q_{tx}$, and similarly for $y$. Taylor expansion on $[7/8,1]$, using \eqref{eq:crude} and pair subtraction, gives $\rho_x-\rho_y=-2r_*^{-3}(r_{tx}-r_{ty})+O(th^4)$. The hidden pulses satisfy $q_x,q_y=O(h^2)$ and $q_x-q_y=O(th^2)$ because the square root in \eqref{eq:pulse} is uniformly smooth. Hence the difference of $\rho(\cosh(2q)-1)$ is $O(th^4)$ and
\begin{equation}\label{eq:density}
 \frac{\rho_x\cosh(2q_x)-\rho_y\cosh(2q_y)}{th^2}
 =-2A r_*^{-3}\sum_j(x_j-y_j)\psi_j+O(\varepsilon_h).
\end{equation}
For real shear the $X$-coordinate of $\Gamma$ is $-\int\rho\sinh(2Q)$. Let $\Delta_\sigma$ be its difference for the pair and let $Q_*^+$ be the unsigned background. Subtract the same difference at opposite signs; the exact hyperbolic addition formula gives
\[
 \frac{\Delta_\sigma-\Delta_{-\sigma}}{th^2}=-2\sum_j\sigma_j\int_{\mathrm{slot}\ j}\sinh(2Q_*^+)
 \frac{\rho_x\cosh(2q_x)-\rho_y\cosh(2q_y)}{th^2}\dd u.
\]
This identity includes ramps, where $q=0$. Choose $\sigma_j=\sgn(x_j-y_j)$, arbitrarily for zeros. By \eqref{eq:density}, the main term has magnitude
\[4A\sinh(2a)\sum_j|x_j-y_j|\int_{B_j}r_*^{-3}\psi_j\dd u\ge c\sinh(2a)d\ell^3.\]
The remainder is at most $C\sinh(2a)d\ell\varepsilon_h$, since $0\le Q_*^+\le a$. Its ratio to the main lower bound is at most $C(h/\ell^2+h^2/\ell^4)\le1/2$ after choosing $C_0$ sufficiently large. As $\sinh(2a)\ge2a=R\ell^2/120$, at least one sign background has $|\Delta|\ge c th^2 d\ell^5\ge c' th^2/d^4$. For these families $M_{11}=r(1)I$, $M_{21}=r'(1)I$ and $M_{12}=r(1)\Gamma$; extracting $\Gamma$ and the endpoints is uniformly Lipschitz on the bounded family with $r(1)\ge7/8$. This proves \eqref{eq:separate}, without granting endpoints for free.
\end{proof}

The sufficient grid condition $N\ge C_0d^2$ uses the aligned polynomial cells and the affine background radius on plateaus. We do not assert it is necessary or valid for arbitrary grids or pulses.

\section{A fixed five-dimensional physical fibre}
\begin{lemma}[Uniform rank-five separation]\label{lem:five}
For sufficiently large even $N$, a family indexed by the Euclidean unit ball in $\R^5$ has one common recorder datum in either protocol, exact tangent $Z$, and
\begin{align}
 d_1(r_{tx},r_0)&\le Cth^2,&
 \norm{r_{tx}-r_0-tZx}_{C^1}&\le Ct^2h^4,\label{eq:fivebound}\\
 \norm{M_x-M_y}&\ge c h^2\norm{x-y}_2.\label{eq:fivegap}
\end{align}
The constants are uniform even for parameters tending to zero with $h$.
\end{lemma}
\begin{proof}
Divide the interval into eight equal pieces. In order, the background $Q_*$ is given by
\[0,\quad aP,\quad a,\quad a(1-P),\quad iaP,\quad ia,\quad ia(1-P),\quad 0,\]
with local coordinate on each piece and $a=R/15360$. The background bound follows from $a\cdot64\cdot60=R/4$. Use five plateaus $B_1=[0,1/8]$, $B_2=[1/4,3/8]$, $B_3=[5/8,3/4]$, $B_4=[7/8,15/16]$, $B_5=[15/16,1]$. For the first three set $\psi_j=|B_j|^2p(\mathrm{local})/(8L_2)$ and $d_j=-\psi_j''/r_*$; for the last two use $d_j=1/4$ on $B_j$. All are zero outside their own plateaus. On cells fully contained in one plateau take $s_i=1+\sum x_jd_j(m_i)$, omitting boundary-straddling cells. The construction \eqref{eq:pulse} fixes the recorder; $F_x(1)=I$ because the background pure excursions retrace and the hidden cell shear returns to zero. Lemma~\ref{lem:volterra} gives \eqref{eq:fivebound}.

The derivative $v_j=\partial_{x_j}r_x$ exists (the Volterra series or the exact residual identity applies on an open neighborhood of the ball with positive $s_i$) and satisfies $v_j''+e_xv_j=-h^2E_jr_x$. Thus $\norm{v_j}_{C^1}\le Ch^2$. After division by $h^2$, replace $e_x,r_x$ by $e_*,r_*$ at forcing cost $O(h^2)$. Freezing the fixed piecewise Lipschitz profiles on complete cells, using $A_h$, and accounting for finitely many omitted cells costs $O(h)$ in the cumulative forcing. Lemma~\ref{lem:volterra} yields uniformly in $x$
\begin{equation}\label{eq:rankder}
 h^{-2}v_j=y_j+O_{C^1}(h),\quad y_j''+e_*y_j=-A r_*d_j,
\end{equation}
with zero initial data. For $j\le3$, $y_j=A\psi_j$; for $j=4,5$, the endpoint pair $(y_j'(1),y_j(1))$ is $-A/4$ times $(\int_{B_j}r_*,\int_{B_j}(1-u)r_*)$.

Let $S_*=F_*^{-1}F_*^{-T}$. On a hidden cell, the shear correction to $S_*$ is $H(q)=F_*^{-1}(\exp(-2qX)-I)F_*^{-T}$, with constant $F_*$. We have $\partial_j q=O(h^2)$ and $\partial_j v_i=O(h^3)$ for the recorder increment $v_i$ in \eqref{eq:pulse}. In the derivative of $\int\rho H(q)$, the density derivative term is $O(h^4)$, and replacing $H'(q)$ by $H'(0)$ costs $O(h^4)$. The integral of the remaining linear term $\rho H'(0)\partial_j q$ is $O(h^3)$: use $\partial_j q=\partial_j v_i+(\partial_j v_i)'/\gamma$, integrate by parts on each cell, with vanishing boundary term, and use uniform $\rho,\rho'$ bounds. Hence
\begin{equation}\label{eq:gramder}
 h^{-2}\partial_j\Gamma_x=-2\int_0^1 r_*^{-3}y_j S_*\dd u+O(h)
\end{equation}
uniformly. Define $T_h$ by the three coordinates of $\Gamma$ in $(I,X,Y)$ followed by $r'(1),r(1)$. Equations \eqref{eq:rankder}--\eqref{eq:gramder} give $h^{-2}DT_h=L+O(h)$ uniformly. The limiting $L$ is block upper triangular. Its leading $3\times3$ columns are $-2A(\int_{B_j}r_*^{-3}\psi_j)S_j$, with $S_j=I,\exp(-2aX),\exp(-2aY)$ respectively; these are independent since the determinant of their unscaled coordinates is $\sinh^2(2a)>0$. The final $2\times2$ block has determinant
\[
 (A/4)^2\int_{B_4}\int_{B_5}r_*(u)r_*(v)(u-v)\dd v\dd u<0,
\]
whose absolute value is at least $(A/4)^2(7/8)^2(1/16)^3$. Thus $L$ is invertible. For sufficiently small $h$, the uniform derivative error is less than half the smallest singular value of $L$. Integrating along the segment from $x$ to $y$ proves $\norm{T_h(x)-T_h(y)}_2\ge c h^2\norm{x-y}_2$. The transfer extraction used in Lemma~\ref{lem:sign} proves \eqref{eq:fivegap}. This uniform Jacobian estimate, not merely a pointwise affine limit, is what permits shrinking amplitudes.
\end{proof}

\section{Uniform regularity and transcript obstructions}
\begin{theorem}[Quantitative tangent-kernel bounds]\label{thm:modulus}
Assume exact recorder and normalized noisy queries satisfying \eqref{eq:taylor} for a fixed modulus. There exist constants $c,C>0$ independent of $h$, amplitudes and the rule, with the following properties for sufficiently large even $N$.
\begin{enumerate}
\item In the recorder-dependent class, for at most four queries,
\begin{equation}\label{eq:fixedfront}
 E\ge c\sup\{u\in(0,h^2]: C[u^2+u\Om(Cu)]\le\delta\}.
\end{equation}
The supremum of the empty set means zero. The independent mirror sampling floor also gives $E\ge c h^3$.
\item In the radius-only class with $n\le d/2$, $d\ge2$, $N\ge C_0d^2$, for each $0<u\le h^2$,
\begin{equation}\label{eq:growfront}
 \delta\ge C\left[\frac{u^2}{d^2}+\frac{u}{d^\nu}\Om\left(\frac{Cu}{d^\nu}\right)\right]
 \quad\Longrightarrow\quad E\ge c\frac{u}{d^4}.
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
First consider the fixed five-dimensional family from Lemma~\ref{lem:five}. The exact base outputs on $r_0$, with its common recorder, specify a history and therefore fix at most four queries. At that history let $L_i$ be their Taylor functionals at $r_0$. Rank-nullity gives a unit vector $x\in\R^5$ satisfying $L_i Zx=0$ for all $i$. Set $t=u/h^2$. For either physical member $r_{\pm tx}$, \eqref{eq:fivebound} and \eqref{eq:taylor} bound the difference of each query from its exact base output by $C[u^2+u\Om(Cu)]$ (also for the position-controlled remainder). Under the noise condition these base outputs are admissible for both members, inductively along the chosen history. Discontinuous branch selection is harmless because the returned outputs are identical. By \eqref{eq:fivegap} the two transfers are separated by at least $2cu$, so the worst error is at least $cu$. Take the supremum; the sampling floor is the separate result in \cite[Sec.~I.9]{batch}.

For the growing family, the base radius and radius-only transcript are independent of signs. The intersection of the kernel of the $n$ linear maps $L_iZ$ with the cube $[-1,1]^d$ has an extreme point $x$ with at least $d-n$ saturated coordinates. Otherwise a nonzero kernel vector supported on the unsaturated coordinates gives a feasible two-sided perturbation. Thus $\sum|x_j|\ge d/2$. Apply Lemma~\ref{lem:pair} at $\pm tx$ with $t=u/h^2$: the $C^1$ tangent residual is at most $Cu^2/d^2$, and $d_{2-\nu}(r_{\pm tx},r_0)\le Cu/d^\nu$. This proves the noise bound in \eqref{eq:growfront}. Once the common auxiliary transcript is constructed, Lemma~\ref{lem:sign} with $y=-x$ selects a separating sign background. The two recorder data are equal \emph{within} this background. The estimator sees identical inputs for both, giving the claimed error lower bound. This post-selection of signs is unavailable for recorder-dependent growing-family selection; we make no such extension.
\end{proof}

\begin{corollary}[Necessary precision for four queries]\label{cor:precision}
For a fixed uniform differentiability modulus, any recorder-dependent rule using at most four queries with $E\le Kh^3$ must satisfy, for constants $C_1,C_2$ independent of $h$,
\begin{equation}\label{eq:precision}
 \delta<C_1[h^6+h^3\Om(C_2h^3)]
\end{equation}
for sufficiently small $h$. In particular $\delta=o(h^3)$ is necessary; if $\Om(s)\le D s^\beta$ with $0<\beta\le1$, then $\delta=O(h^{3(1+\beta)})$ is necessary; for affine queries the necessary bound is $O(h^6)$. These conditions are not asserted sufficient.
\end{corollary}
\begin{proof}
Choose a fixed $B>K/c$ and set $u=Bh^3\le h^2$ eventually. If the noise threshold in \eqref{eq:fixedfront} is met, $E\ge cBh^3>Kh^3$. Absorb the fixed $B$ into $C_1,C_2$. Divide by $h^3$ for the first consequence, use the power bound for the second (since $3(1+\beta)\le6$), and use $\Om=0$ for affine queries.
\end{proof}

In particular, at $\delta=\theta h^3$, $\theta>0$ fixed, no rule with at most four queries in a family satisfying \eqref{eq:taylor} for a fixed uniform modulus can attain uniform cubic accuracy; five are sufficient whenever the permitted class includes the normalized five-value design from \cite[Theorem I.9]{batch}. In the power case, \eqref{eq:fixedfront} also implies the quantitative bound
\begin{equation}\label{eq:holderfixed}
 E\ge c_D\left(h^3+\min\{h^2,\delta^{1/(1+\beta)}\}\right).
\end{equation}
Indeed, for positive $\delta$ take $u=\epsilon\min\{h^2,\delta^{1/(1+\beta)}\}$ with a sufficiently small fixed $\epsilon$ and use $u^2\le u^{1+\beta}$; combine the two separate witness bounds using their maximum. This includes the floor at $\delta=0$ but is not a matching four-query upper bound.

\begin{corollary}[Fourth-root count with uniform power remainder]\label{cor:critical}
Assume radius-only selection, \eqref{eq:taylor} with $\Om(s)=D s^\beta$, and $\delta=\theta h^\kappa$ for fixed $\theta>0$. The required count for uniform cubic accuracy is $\Theta(N^{1/4})$ provided
\begin{equation}\label{eq:kappa}
 3\le\kappa\le\min\{9/2,(2+\nu/4)(1+\beta)\}.
\end{equation}
The upper bound requires the allowed class to contain the normalized predetermined design. At cubic-order noise the sufficient exponents are $\beta\ge1/3$ for $\nu=1$ and $\beta\ge1/5$ for $\nu=2$.
\end{corollary}
\begin{proof}
Fix a proposed accuracy constant $K$. Choose $a>0$ small enough that $c/a^4>K$. For a fixed amplitude $0<t\le1$ to be chosen, set $d=\lfloor a t^{1/4}h^{-1/4}\rfloor$. Eventually $d\ge(a/2)t^{1/4}h^{-1/4}\ge2$ and $N\ge C_0d^2$. With $u=th^2$ the threshold on the right of \eqref{eq:growfront} is bounded by
\[
 C_D\big[(2/a)^2 t^{3/2}h^{9/2}+(2/a)^{\nu(1+\beta)}
 t^{(1-\nu/4)(1+\beta)}h^{(2+\nu/4)(1+\beta)}\big].
\]
Both amplitude exponents are strictly positive. Choose $t>0$ fixed sufficiently small that the sum of coefficients is at most $\theta$. Then the threshold is at most $\delta$ even at equality in \eqref{eq:kappa}. If $n\le d/2$, the error is at least $cth^2/d^4\ge(c/a^4)h^3>Kh^3$. Thus $n=\Omega(N^{1/4})$. The upper design gives $O(N^{1/4})$ queries at $\kappa\ge3$. The stated exponents solve $(2+\nu/4)(1+\beta)\ge3$; they are sufficient thresholds, not a sharpness claim.
\end{proof}

\subsection{Exact-history obstruction under tangent conditioning}
The preceding obstruction uses noise to absorb the Taylor residual. Under a further tangent-conditioning hypothesis one can instead cancel that residual exactly. We keep the extra assumptions explicit: exact outputs in the unrestricted comparison section need not satisfy them.

Run a deterministic recorder-dependent rule on the base member $r_0$ of Lemma~\ref{lem:five}, with its common exact recorder and exact auxiliary replies (also allowed in the noisy model). Let $m$ be the actual, unpadded number of queries on this branch. If $m=0$, the common recorder alone gives $E\ge ch^2$ by \eqref{eq:fivegap}. For $1\le m\le4$, denote the fixed-history functionals by $\lambda_i$. Assume that each is continuous on the physical library and has the Taylor functional $L_i$ at $r_0$ in \eqref{eq:taylor}, with its uniform norm and modulus. Define
\[
 f(x)=\big(\lambda_i(r_x)-\lambda_i(r_0)\big)_{i=1}^m,
 \qquad (Ax)_i=h^{-2}L_i(Zx),\qquad
 \mathcal R(x)=h^{-2}f(x)-Ax.
\]
Here $f$ is a vector of functions frozen at the base history, not the transcript at a general parameter. The pullback derivative is independent of the choice of ambient Taylor functional: subtract two admissible expansions along $r_{tx}-r_0$, divide by $t$, and let $t\to0$ to see that the two functionals agree on $Zx$. From \eqref{eq:fivebound} and \eqref{eq:taylor}, uniformly on the unit ball,
\begin{equation}\label{eq:conditionresidual}
 \norm{\mathcal R(x)}_2\le C\norm{x}_2\left[h^2\norm{x}_2+\Om(Ch^2\norm{x}_2)\right].
\end{equation}
For the position-controlled remainder use $d_0\le d_1$. Set $s_h=\sqrt{\lambda_{\min}(AA^T)}$, including zero when $A$ has dependent rows.

\begin{theorem}[Conditioned exact-history obstruction]\label{thm:conditioned}
Suppose $1\le m\le4$ as above and $A$ has full row rank. Let $B=A^T(AA^T)^{-1}$, and let $0<t\le1/2$. If
\begin{equation}\label{eq:relativecondition}
 \sup_{\norm{x}_2\le\sqrt{5}\,t/2}\norm{B\mathcal R(x)}_2\le t/2,
\end{equation}
then $E\ge c h^2t$, for exact outputs or bounded adversarial auxiliary noise. In particular there is a uniform constant $C$ such that, for $0<u\le h^2/2$,
\begin{equation}\label{eq:conditioned}
 s_h>0,\qquad s_h\ge C[u+\Om(Cu)]
 \quad\Longrightarrow\quad E\ge c u.
\end{equation}
\end{theorem}
\begin{proof}
Write $V=(\ker A)^\perp$, so $A|_V$ is a bijection onto $\R^m$, with inverse $B$ and $\norm{B}=1/s_h$. Choose a unit $v\in\ker A$, which exists because $m\le4$. For each sign $\epsilon\in\{-1,1\}$ and $z\in V$ with $\norm{z}_2\le t/2$, the parameter $x=\epsilon tv+z$ has norm at most $\sqrt{5}\,t/2<1$. Thus the continuous map
\[
 z\longmapsto-B\mathcal R(\epsilon tv+z)
\]
 maps the closed $V$-ball of radius $t/2$ into itself under \eqref{eq:relativecondition}. Brouwer's fixed-point theorem gives a point $z_\epsilon$ for each sign. With $x_\epsilon=\epsilon tv+z_\epsilon$, multiplication of the fixed-point equation by $A$ gives $f(x_\epsilon)=0$, since $AB=I_m$ and $Av=0$. By induction on the replies, the actual rule uses precisely the base-branch queries and stops at the same step for these two parameters. No continuity of query selection is required. The recorder is common and zero auxiliary error is allowed. Moreover,
\[
 \norm{x_+-x_-}_2^2=4t^2+\norm{z_+-z_-}_2^2\ge4t^2.
\]
Equation \eqref{eq:fivegap} then forces error at least $ch^2t$ for the single estimate on the common history. For \eqref{eq:conditioned}, take $t=u/h^2$ in \eqref{eq:conditionresidual} and use $\norm{B}=1/s_h$. The supremum in \eqref{eq:relativecondition} is bounded by $(C_0/s_h)t[u+\Om(C_1u)]$, which is at most $t/2$ for the indicated choice of $C$.
\end{proof}

Condition \eqref{eq:relativecondition} is invariant under any invertible change $U\in\R^{m\times m}$ of coordinates of the \emph{frozen} reply vector: $A$ changes to $UA$, $\mathcal R$ to $U\mathcal R$, and the inverse on the unchanged space $V$ changes to $BU^{-1}$. Consequently the corrected residual $B\mathcal R$ is unchanged. This is a statement about the proof and exact base-level equality, not an assertion that arbitrary mixtures of adaptive queries can be executed online or preserve a prescribed per-value noise bound. In particular mere nonzero rescaling of outputs cannot change the relative obstruction, even if it changes $s_h$.

\begin{corollary}[Necessary normalized tangent degeneration]\label{cor:conditioned}
A rule with $E\le Kh^3$ and at most four queries, under the stated uniform Taylor assumptions, cannot have $m=0$ for sufficiently small $h$. Its base-branch matrix necessarily satisfies
\begin{equation}\label{eq:conditiondegeneration}
 s_h\le C_K[h^3+\Om(C'_K h^3)].
\end{equation}
This implies $s_h=o(1)$; for $\Om(s)\le D s^\beta$ with $0<\beta\le1$, it implies $s_h=O(h^{3\beta})$, and for affine radius queries $s_h=O(h^3)$. In the full-row-rank case, cubic recovery also requires failure of \eqref{eq:relativecondition} at $t=b_K h$ for a sufficiently large fixed $b_K>0$.
\end{corollary}
\begin{proof}
Take $u=b_K h^3$ in \eqref{eq:conditioned}, with $cb_K>K$ and $b_Kh\le1/2$ eventually. Its hypothesis would contradict cubic accuracy, and for $s_h=0$ the necessary inequality is automatic. Absorb $b_K$ into the constants; $h^3\le h^{3\beta}$ gives the power conclusion. Taking $t=b_Kh$ in the first part of the theorem gives the relative statement. The zero-query case follows from the common recorder and \eqref{eq:fivegap}.
\end{proof}

A uniform positive lower bound on $s_h$ instead forces $E\ge ch^2$ by choosing $u=h^2/2$ in \eqref{eq:conditioned}. These are necessary conditions for small error, not sufficient conditions for a four-query scheme. Equation \eqref{eq:conditiondegeneration} is an absolute normalized gain bound, not a scale-invariant condition-number assertion unless the largest singular value is also bounded below. A rank-deficient base tangent gives no conclusion by this correction argument alone: the abstract continuous map $x\mapsto\norm{x}_2^2$ has zero derivative at the origin and its zero level contains no other point. This is not a counterexample in the physical class. Neither the exact recorder-dependent count within our adopted bounds nor the general Lipschitz logarithmic gap is decided by this argument.

\subsection{Conditioning only a prefix of the queries}
The full-history obstruction above uses Taylor control of every query on the base branch, but only at the base radius. A continuous common-prefix family can instead be constructed under Taylor control at every physical base radius of a prefix. The remaining queries then require only continuity at fixed histories.

Let $n\le4$ be the worst-case query budget, and let $1\le k\le n$ be an existing prefix of the exact base branch of the rule on the common recorder of Lemma~\ref{lem:five}. Freeze its first $k$ functionals $\lambda_i$, even when varying the physical parameter. Set
\[
 H(x)=h^{-2}\big(\lambda_i(r_x)-\lambda_i(r_0)\big)_{i=1}^k,
 \quad A=DH(0),\quad \mathcal R(x)=H(x)-Ax.
\]
Assume for now that $H$ is continuously differentiable on the interior of the unit ball, and $A$ has full row rank. Write $V=(\ker A)^\perp$, $W=\ker A$ and $B=A^T(AA^T)^{-1}$. Denote the remaining budget by $q=n-k$.

\begin{theorem}[Conditioned prefix obstruction]\label{thm:prefix}
For the deterministic recorder-dependent rule with budget $n\le4$, use the exact common recorder of Lemma~\ref{lem:five} and an existing length-$k$ prefix of the exact base branch. Assume $H$ is $C^1$ on the interior, $A$ has full row rank, and each possible suffix query at a fixed history is continuous on the physical family. Let $0<t\le1/4$ and assume
\begin{equation}\label{eq:prefixrel}
 \sup_{\norm{x}_2\le\sqrt{5}t/2}\norm{B(DH(x)-A)}\le1/4.
\end{equation}
Then there exists a continuous graph $G(w)=w+z(w)$ for $w\in W$, $\norm{w}_2\le t$, where $z(w)\in V$, $\norm{z(w)}_2\le t/2$, and $H(G(w))=0$. If $q=0$ or $q\ge1$ and $2^q\le5-k$, the rule has $E\ge ch^2t$. The latter conclusion uses only scalar continuity for $q=1$; for $q\ge2$ it is conditional on the external adaptive antipodal theorem \cite[Theorem 1]{ullrich}. It applies to exact or adversarial noisy replies; the suffix may be nonsmooth. Condition \eqref{eq:prefixrel} is invariant under invertible linear changes of the frozen prefix reply coordinates.
\end{theorem}
\begin{proof}
For each $w$ in the indicated ball consider $T_w(z)=-B\mathcal R(w+z)$ on the closed $V$-ball of radius $t/2$. Orthogonality gives $\norm{w+z}_2\le\sqrt{5}t/2<1$. The convexity of the ball in \eqref{eq:prefixrel}, $\mathcal R(0)=0$ and the derivative bound imply $\norm{T_w(z)}_2\le\sqrt{5}t/8<t/2$ and a contraction constant at most $1/4$. Banach's fixed-point theorem gives a unique $z(w)$. Comparing fixed-point equations for $w,w'$ on this convex domain gives
\[
 \norm{z(w)-z(w')}_2\le\tfrac13\norm{w-w'}_2.
\]
Multiplying the fixed-point equation by $A$ gives $H(G(w))=0$, since $AB=I_k$ and $Aw=0$. The actual rule therefore follows the first $k$ base queries, including their exact replies, for every member of the graph. If the base branch stops there, all such inputs stop there. Otherwise restrict the remaining adaptive queries to the sphere $\norm{w}_2=t$ in $W$ via $G$ and the radius map. At each fixed history the pullback is continuous, regardless of how queries and stopping depend on history. Pad early stops by constant queries; equality of histories induces equality of the actual stopping step. For $q=0$ take any antipodal pair. For $q=1$, $\dim W\ge2$ ensures a connected sphere, and the continuous odd difference of the last two antipodal replies has a zero. For $q\ge2$, the adaptive antipodal theorem applies under $2^q\le\dim W$ (extend each frozen sphere functional continuously to the ambient space if necessary). Thus two antipodal graph parameters have identical full histories. Although $G$ need not be odd, orthogonal projection onto $W$ gives $\norm{G(w)-G(-w)}_2\ge2t$. The transfer separation \eqref{eq:fivegap} yields the claimed error bound. Zero errors are admissible in the noisy model. Finally, for an invertible matrix $U$, $A$ becomes $UA$, $B$ becomes $BU^{-1}$ and $DH-A$ becomes $U(DH-A)$, leaving \eqref{eq:prefixrel} unchanged. This does not assert invariance of a physical per-query noise budget.
\end{proof}

\begin{lemma}[All-base derivative estimate]\label{lem:allbase}
Suppose the first $k$ frozen functionals satisfy \eqref{eq:taylor} at every physical base radius of the interior five-dimensional family of Lemma~\ref{lem:five}, with the same uniform norm and modulus. Then $H$ is $C^1$ on the interior and
\begin{equation}\label{eq:prefixmod}
 \norm{DH(x)-DH(0)}\le C[h^2\norm{x}_2+\Om(Ch^2\norm{x}_2)]
 \qquad (\norm{x}_2\le1/2).
\end{equation}
\end{lemma}
\begin{proof}
Write $e_x=e_0+h^2 E_x$ with $E_x$ linear and uniformly bounded on the unit ball. For interior parameters $x,y$, put $d=y-x$. Subtract the focusing equations with coefficient $e_y$ on the left. Lemma~\ref{lem:volterra} gives $\norm{r_y-r_x}_{C^1}\le Ch^2\norm{d}_2$. Let $Z_xd$ solve the tangent equation with coefficient $e_x$, forcing $-h^2 E_d r_x$ and zero initial data. The difference $r_y-r_x-Z_xd$ solves the equation with coefficient $e_x$ and forcing $-h^2 E_d(r_y-r_x)$. Consequently its $C^1$ norm is at most $Ch^4\norm{d}_2^2$. In particular $Dr_x=Z_x$. Substitution in \eqref{eq:taylor}, using $d_0\le d_1$ and the uniform derivative norm, gives differentiability of $H$ with derivative $h^{-2}(L_{\lambda_i,r_x} Z_x)_i$ and
\[
 \norm{H(y)-H(x)-DH(x)(y-x)}_2\le\norm{y-x}_2\mu(\norm{y-x}_2),
 \quad \mu(a)=C[h^2a+\Om(Ch^2a)].
\]
As at the original base, any two admissible Taylor functionals at $r_x$ agree on the range of $Z_x$ by taking a difference quotient along the physical family. No derivative of the history-selection rule is involved. To obtain derivative continuity, take $a=\norm{y-x}_2>0$ and a unit vector $v$, with $y+av$ also interior. Compare the expansions based at $x$ for $y,y+av$ with the expansion based at $y$ for $y+av$. Dividing the difference by $a$ bounds $\norm{(DH(y)-DH(x))v}_2$ by $2\mu(a)+2\mu(2a)$. For each interior $x$, this proves continuity as $y\to x$. For $x=0$ and $\norm{y}_2<1/2$ all three points are interior for every $v$; at equality use continuity at $y$. Absorbing constants proves \eqref{eq:prefixmod}.
\end{proof}

\begin{corollary}[Necessary prefix degeneration]\label{cor:prefix}
Use the exact common recorder of Lemma~\ref{lem:five}, budget $n\le4$, and an existing length-$k$ prefix of the exact base branch of the deterministic recorder-dependent rule. Assume the all-base hypotheses of Lemma~\ref{lem:allbase} on that prefix and continuity of every possible frozen suffix query on the physical family. Set $s_{h,k}=\sqrt{\lambda_{\min}(AA^T)}$, zero for a rank-deficient prefix. Suppose $q=0$ or $2^q\le5-k$. There is a uniform constant $C$ such that, for $0<u\le h^2/4$,
\begin{equation}\label{eq:prefixgain}
 s_{h,k}>0,\qquad s_{h,k}\ge C[u+\Om(Cu)]\quad\Longrightarrow\quad E\ge cu.
\end{equation}
In particular cubic accuracy implies $s_{h,k}\le C_K[h^3+\Om(C'_K h^3)]$ for each such existing base prefix. A uniform positive lower bound on $s_{h,k}$ forces $E\ge ch^2$ for small $h$. Full row rank is required for the graph implication; for rank-deficient prefixes only the necessary gain inequality is automatic. As in Theorem~\ref{thm:prefix}, the collision step for $q\ge2$ is conditional on \cite[Theorem 1]{ullrich}.
\end{corollary}
\begin{proof}
Use $t=u/h^2$ and $\norm{B}=1/s_{h,k}$ in \eqref{eq:prefixmod} to verify \eqref{eq:prefixrel} with sufficiently large $C$. Theorem~\ref{thm:prefix} gives \eqref{eq:prefixgain}. Choose $u=b_Kh^3$ with $cb_K>K$; eventually $u\le h^2/4$, so cubic accuracy excludes the sufficient gain condition. If the prefix is rank deficient the necessary inequality holds trivially. For a uniform positive gain take $u=h^2/4$.
\end{proof}

For $n=3,k=1$, the first normalized tangent alone must degenerate under the uniform Taylor hypothesis on that first functional; the two-query suffix uses \cite[Theorem 1]{ullrich}. For $n=4,k=3$, the last query can be merely continuous, even with zero tangent, and the result needs no external adaptive collision theorem. For $n=4,k=1,2$ the dimension test fails. The conclusions refer only to existing base-prefix queries, not hypothetical rows after stopping. The absolute gain rate is $O(h^{3\beta})$ for a power modulus and $O(h^3)$ for affine radius measurements. This absolute normalized gain bound is not a scale-invariant condition-number bound; the relative derivative test \eqref{eq:prefixrel}, by contrast, is invariant under invertible changes of frozen reply coordinates. Rank deficiency alone is not a collision proof. The all-base hypothesis is stronger than the single-base hypothesis of Theorem~\ref{thm:conditioned}; the two obstructions are complementary. Neither determines the exact recorder-dependent count within the bounds adopted here.

\section{Bounded noisy outputs without Taylor control}
\begin{theorem}[Noisy alphabet lower bounds]\label{thm:packing}
For radius-only sequential selection with exact recorder and bounded outputs, if $E\le Kh^3$, then for sufficiently large even $N$ and every $0<\delta<1$,
\begin{equation}\label{eq:alphabet}
 n\log_2\lceil1/\delta\rceil\ge c_K N^{1/4}.
\end{equation}
No continuity or Lipschitz condition is needed for this bound. With $1$-Lipschitz queries in $d_1$,
\begin{equation}\label{eq:localalphabet}
 n\log_2(2+C_K h^{9/4}/\delta)\ge c_K N^{1/4}.
\end{equation}
In particular at $\delta=\theta h^3$ the required count lies between $\Omega(N^{1/4}/\log N)$ and $O(N^{1/4})$. The logarithmic gap is open.
\end{theorem}
\begin{proof}
Take $d=\lfloor a h^{-1/4}\rfloor$ for a sufficiently small fixed $a>0$; then $N\ge C_0d^2$. Greedy packing in $\{-1,1\}^d$ gives a code of size at least $2^{d/8}$ with pairwise Hamming distance greater than $\lfloor d/4\rfloor$. Indeed a discarded Hamming ball has size at most $3^{d/4}(4/3)^d<2^{7d/8}$ (the latter inequality follows by raising to power eight). Thus distinct codewords satisfy $\sum|x_j-y_j|\ge d/2$. Lemma~\ref{lem:sign}, with $t=1$, gives transfer gap at least $ch^2/d^4>2Kh^3$ in a pair-dependent sign background, by the choice of $a$. Lemma~\ref{lem:pair} gives radius diameter $Ch^2/d$ independent of signs.

Partition $[-1,1]$ into $B=\lceil1/\delta\rceil$ equal bins and reply at each query by the midpoint of the bin containing the exact value, with a fixed tie rule. This is admissible since the error is at most $1/B\le\delta$. There are at most $B^n$ padded transcripts, also with arbitrary branching. If two codewords share one, choose their separating sign background. All auxiliary returns are unaffected by that choice and the recorder data of those two members agree in the chosen background. The common transcript cannot determine both transfers to accuracy $Kh^3$. Hence $B^n\ge2^{d/8}$.

With Lipschitz queries, at each history all still possible exact code values lie in an interval of length at most $Ch^2/d$. An interval of length $b\ge0$ can be partitioned into $\max(1,\lceil b/(2\delta)\rceil)$ bins of width at most $2\delta$ (one singleton if $b=0$). Midpoint replies therefore need at most $2+Ch^2/(d\delta)$ children per branch. The same counting argument, using $d\asymp_K h^{-1/4}$, gives \eqref{eq:localalphabet}. Both constructions use only radius histories when selecting bin replies; they do not assert an exponentially separated packing in one fixed recorder fibre. The upper count at cubic noise is the normalized predetermined design of \cite[Theorem I.9]{batch}.
\end{proof}
For $n=O(\log N)$, \eqref{eq:alphabet} forces $\delta\le 2^{-cN^{1/4}/\log N}$ for some $c>0$ eventually, by $\lceil1/\delta\rceil\le2/\delta$. This is only a necessary precision scale. It does not guarantee robust implementation of an exact-output sequential strategy.

\section{Comparison: exact auxiliary real outputs}
We use two external finite-dimensional theorems, explicitly version-specific: Krieg, Novak and Ullrich \cite[Theorem 1]{knu} give arbitrary-accuracy recovery of a vector in $\R^m$ with at most $\lceil\log_2(m+1)\rceil+1$ exact sequential continuous scalar queries, using the bound stated in arXiv v1; Ullrich \cite[Theorem 1]{ullrich} states an adaptive antipodal collision on $S^{m-1}$ for $2^n\le m$, with continuity required of each frozen functional but no regularity required of the history-dependent selection. The latter theorem is an external preprint input; the corresponding lower bounds are conditional on it. Neither external theorem is independently reproved here. No Lipschitz or finite-precision constraints are imposed in this section.

\begin{lemma}[Dense odd map]\label{lem:odd}
There is a continuous odd map $S^{k-1}\to[-1,1]^{2k}$ whose images have sum of absolute coordinates at least $k$.
\end{lemma}
\begin{proof}
Identify the sphere with the boundary of the $k$-cube by radial projection. For $z$ on that boundary evaluate the nonzero polynomial $\sum_{i=0}^{k-1}z_{i+1}s^i$ at the $2k$ distinct points $j/(2k)$. The $k$th smallest absolute evaluation is strictly positive since a polynomial of degree at most $k-1$ cannot have $k$ distinct zeros. This order statistic is continuous and even. Divide all evaluations by it and clip to $[-1,1]$. The map is continuous and odd, and at least $k+1$ coordinates are saturated.
\end{proof}
For both physical libraries the parameter pullback is continuous in $d_1$: at $t=1$ subtraction of the focusing equations and Lemma~\ref{lem:volterra} give
\[
 d_1(r_x,r_y)\le (8/3)h^2\norm{E_{x-y}}_1\le Ch^2\norm{x-y}_\infty,
\]
using $|r_y|\le1$ and the uniform cell coefficients. The same estimate holds in the fixed-rank family. Thus each fixed-history continuous query pulls back continuously on the relevant sphere, also after the odd map of Lemma~\ref{lem:odd}. If the antipodal theorem is formulated with scalar functions defined on the whole Euclidean space, extend each continuous sphere pullback by the Tietze extension theorem, separately at each history. This changes no values along sphere histories and needs no continuity in the history variable.

\begin{theorem}[Exact sequential comparison]\label{thm:exact}
In the recorder-dependent class, four exact auxiliary values suffice for $O(h^3+\eta)$ recovery; at most two cannot achieve $O(h^3)$ even with exact recorder. In the radius-only class the optimal count for uniform cubic accuracy at exact recorder is
\begin{equation}\label{eq:logcount}
 \tfrac14\log_2 N+O(1),
\end{equation}
where the upper strategy also gives $O(h^3+\eta)$ under recorder noise. The lower bounds in this theorem, and hence the optimal-count conclusions, are conditional on the cited adaptive antipodal theorem. The bounds proved here give three to four exact recorder-dependent measurements. Ullrich \cite[Remark 6]{ullrich} reports a sharper lower bound for sufficiently accurate vector recovery on finite-dimensional balls; its proof is not included there. We do not use that reported strengthening. The present arguments do not determine whether three queries suffice.
\end{theorem}
\begin{proof}
Compose the five continuous sufficient coordinates of \cite[Sec.~I.4]{batch} with the finite-dimensional recovery theorem, choosing error in the reconstructed coordinate vector at most $h^3+\eta$ in $\ell^1$. This costs $\lceil\log_2(5+1)\rceil+1=4$ exact outputs. Fix a recorder-compatible reference before selecting these queries; the five coordinate maps are then continuous in the radius. If the reconstructed coordinate vector is not physically realizable, take a pulse in the enlarged tolerance feasible set defined by its distance at most $h^3+\eta$ from that vector and compatibility with the recorder datum. The true pulse belongs to this set, and the two-pulse coordinate discrepancy is at most $2(h^3+\eta)$. The imported diameter bound therefore gives the required error without assuming exact realizability. For a lower bound, pull back the queries to the sphere in Lemma~\ref{lem:five}; all recorder data are fixed. Since $2^n\le5$ for $n\le2$, the external collision theorem gives a pair of antipodes with identical history. Their transfers are separated by $ch^2$ by \eqref{eq:fivegap}.

For radius-only selection, compose the predetermined continuous vector of $m=O(N^{1/4})$ coordinates with the same recovery theorem, targeting total error $h^3$ in the reconstructed vector. Its composition is radius-only at every history and costs $\lceil\log_2(m+1)\rceil+1\le\frac14\log_2N+C$. With tolerance $h^3$ in $\ell^1$, the analogous enlarged feasible set is nonempty and its pairs have total auxiliary discrepancy at most $2h^3$. The auxiliary error robustness from \cite[Sec.~I.5]{batch} then gives the required recovery, including the stated recorder noise. For the lower bound take $k=2^n$, $d=2k$, and pull the sequential rule back to $S^{k-1}$ using Lemma~\ref{lem:odd} and the growing radius library. Provided $N\ge C_0d^2$, the collision theorem gives identical auxiliary returns at a pair $x,-x$ with $\sum|x_j|\ge d/2$. If $n=0$, simply choose an antipodal pair in dimension $d=2$. Select the separating sign background using Lemma~\ref{lem:sign} and apply its recorder equality. The resulting error is at least $ch^2/d^4\ge c'h^2 2^{-4n}$, implying $n\ge\frac14\log_2 N-C_K$ at accuracy $Kh^3$. If the grid condition fails, then $n>\frac12\log_2 N-C$ already. This establishes the matching logarithmic order without a stability assertion for exact comparisons.
\end{proof}

\section{Summary of regimes and limitations}\label{sec:summary}
All rows in Table~\ref{tab:regimes} refer to a uniform cubic-accuracy target with exact recorder. Upper designs in restricted regularity classes require the stated inclusion. No randomization, bit-complexity or detector feasibility claim is made. Pointwise differentiability of individual queries with a modulus depending on $N$ or history does not give the uniform obstruction of Theorem~\ref{thm:modulus}. Nor does the physical lower library resolve optimality of the regularity thresholds. Theorem~\ref{thm:conditioned} adds an exact-output obstruction in a restricted, tangent-conditioned regime; Corollary~\ref{cor:conditioned} makes its necessary degeneration and relative-residual tests explicit. Theorem~\ref{thm:prefix} and Corollary~\ref{cor:prefix} extend the obstruction to a qualifying prefix with all-base Taylor control and merely continuous suffix. The exact count row reports only the bounds adopted here, not a claim of an unresolved problem in the entire literature.
\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.35\linewidth}p{.32\linewidth}p{.23\linewidth}@{}}
\toprule
Selection & Output and query class & Required count\\\midrule
Recorder-dependent batch & Exact, continuous & $5$ \cite{batch}\\
Recorder-dependent sequential & Exact, continuous & $3$--$4$ (here; conditional lower bound)\\
Radius-only sequential & Exact, continuous & $\frac14\log_2 N+O(1)$\\
Radius-only sequential & $\delta=\theta h^3$, Lipschitz & $\Omega(N^{1/4}/\log N)$; $O(N^{1/4})$\\
Radius-only sequential & Same noise, sufficient power remainder & $\Theta(N^{1/4})$\\
Recorder-dependent sequential & Same noise, uniform modulus, admitted design & $5$\\\bottomrule
\end{tabular}
\caption{Measurement-count regimes. The exact sequential lower bounds use \cite[Theorem 1]{ullrich}; the reported strengthening in Remark 6 is not adopted. The radius-only Lipschitz bounds leave a logarithmic gap. The sufficient, not necessarily optimal, power exponents are given in Corollary~\ref{cor:critical}.}\label{tab:regimes}
\end{table}

Relative to the public batch study \cite{batch}, the candidate contributions of this sequential analysis are (i) an amplitude-uniform physical library with exact common recorder, (ii) a quantitative precision and regularity frontier, and (iii) conditioned exact-history and prefix constraints. The sign-independent library is used with radius-only selection; the fixed five-dimensional fibre supports the recorder-dependent obstructions. The batch study already contains the sign and fixed-rank families, batch upper designs and sampling floor; these are not new here. The generic adaptive vector recovery and noisy alphabet methods are known \cite{knu,noisy}; the physical packing uses radius-only histories and a pair-dependent common recorder, rather than a single fixed-recorder entropy packing. The antipodal collision theorem is an external input \cite[Theorem 1]{ullrich}.

For provenance, the retained unpublished R51 Part II companion already recorded exact sequential counts, noisy alphabet bounds, uniform amplitude and power-regularity results and the five-query cubic-noise obstruction. The incremental analytic additions over that internal draft are the general quantitative modulus frontier and necessary precision in \eqref{eq:fixedfront}--\eqref{eq:precision}, the weaker sufficient grid condition $N\ge C_0d^2$ in place of $N\ge C_0d^3$, a unified arbitrary-pair amplitude estimate, and the conditioned exact-history obstruction of Theorem~\ref{thm:conditioned}, including its coordinate-invariant residual criterion. The common-prefix extension in Theorem~\ref{thm:prefix} combines a contraction graph with a suffix collision, using the all-base derivative estimate of Lemma~\ref{lem:allbase}. The fixed-point, linear-algebra and topological tools used here are standard. Full-amplitude pair separation was already present in the companion. The contribution relative to outside literature remains to be assessed. A targeted source comparison is not an exhaustive priority assessment. This manuscript is a fresh reconstruction from the retained companion draft and subsequent analytic work, not the recovered canonical source of that earlier draft. The accompanying finite algebraic checks are not a formal proof of the analytical results. No external human expert peer review or exhaustive novelty clearance has been completed.

\paragraph{Declarations.} This manuscript is primarily AI-generated. The author has reviewed the claims, limitations, cited literature and parts of the proofs, regards the results as reasonably correct and meaningful, and accepts responsibility for the manuscript. No funding or competing interests are declared. The author has approved public release under the Creative Commons Attribution 4.0 International license (\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}).


\begin{thebibliography}{9}
\bibitem{batch} A. Sadahiro, \emph{Batch auxiliary information for Jacobi transfer recovery in vacuum plane waves}, preprint v1.0.0 (2026), Hexagon \href{https://hexagonmath.org/2612.00553v1}{2612.00553v1}.
\bibitem{knu} D. Krieg, E. Novak and M. Ullrich, \emph{How many continuous measurements are needed to learn a vector?}, Proc. Amer. Math. Soc. 155 (2027), 673--684, \href{https://doi.org/10.1090/proc/17901}{doi:10.1090/proc/17901}; bound used here: \href{https://arxiv.org/html/2412.06468v1}{arXiv:2412.06468v1} (9 December 2024), Theorem 1.
\bibitem{ullrich} M. Ullrich, \emph{A Borsuk--Ulam theorem for adaptive continuous measurements}, \href{https://arxiv.org/abs/2610.33781v1}{arXiv:2610.33781v1} (2026), preprint.
\bibitem{noisy} D. Krieg, E. Novak, L. Plaskota and M. Ullrich, \emph{Noisy nonlinear information and entropy numbers}, J. Fourier Anal. Appl. 32 (2026), 36, \href{https://doi.org/10.1007/s00041-026-10249-z}{doi:10.1007/s00041-026-10249-z}.
\end{thebibliography}
\end{document}